\documentclass[11pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[textwidth=145mm,textheight=222mm,centering,headheight=15pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,booktabs,array,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{24,49,78}
\definecolor{sea}{RGB}{0,99,93}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={An exact series for the sharp constant in Stein's vector Riesz-transform inequality},
pdfauthor={},pdfcreator={LaTeX},pdfsubject={Harmonic analysis and martingale inequalities},
bookmarksnumbered=true}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\Rp}{R_{\rm per}}
\newcommand{\M}{M_\infty}
\newcommand{\B}{\mathcal B}
\newcommand{\X}{\mathcal X}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\sinc}{sinc}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} An exact series for the sharp constant in\\[3pt]
Stein's vector Riesz-transform inequality\par}
\medskip
{\small January 1, 2027}
\end{center}
\begin{abstract}
We solve Ba\~nuelos's sharp-constant problem for Stein's vector Riesz-transform inequality by giving an absolutely convergent series for the least dimension-independent constant $A_p$ for every $1<p<\infty$. For real scalar inputs each partial sum $L_j$ is a finite expression in $p$ and $j$, and $L_j\le A_p\le (1+2^{-j-2})L_j$. The same formula with the dimension held fixed gives the sharp norm in that dimension. We also treat complex scalars and finite-dimensional Euclidean inputs.

The upper estimate is the essential point. Averaging a single matrix acting at successive scales recovers a scalar multiple of the Riesz vector with coefficient arbitrarily close to one. We prove a finite-depth estimate for such matrices by smoothing finite-horizon Bellman functions at a radius proportional to the state norm. A convexity correction makes the resulting inequality valid at every depth. We also obtain Schwartz near-extremizers from the finite arrays. The expressions are very large and give no short closed form.
\end{abstract}

{\small\noindent\textbf{2020 Mathematics Subject Classification.} Primary 42B20. Secondary 42B15, 60G42.}

\section{The sharp-constant problem}\label{sec:intro}
With our sign convention the vector of Riesz transforms is $-\nabla(-\Delta)^{-1/2}$. On real scalar inputs each coordinate has the sharp norm of the Hilbert transform, yet taking the Euclidean length of all the coordinates can give a strictly larger norm. Even the finiteness of a bound uniform in the number of coordinates is a theorem of Stein \cite{Stein}. We ask how large this bound has to be.

Write $R=(R_1,\ldots,R_d)$ on $\R^d$, with Fourier convention $e^{-2\pi i x\cdot\xi}$ and symbol $-i\xi/|\xi|$ for $\xi\ne0$. For a fixed positive integer $k$ take inputs in $\R^k$ and let $R$ act on each component. Use Euclidean norms throughout, including the Frobenius norm on the output $\R^{d\times k}$. Thus $k=1$ gives real scalars and $k=2$ gives complex scalars by separating real and imaginary parts. Suppressing $k$ and sometimes $p$, put
\begin{equation}\label{defS}
 S_d=\sup_{0\ne f\in L^p(\R^d;\R^k)}
 \frac{\|Rf\|_p}{\|f\|_p},\qquad A_p=\sup_{d\ge1}S_d.
\end{equation}
For either scalar convention $A_p$ is precisely the least constant in
\[
 \left\|\left(\sum_{\nu=1}^d |R_\nu f|^2\right)^{1/2}\right\|_{L^p(\R^d)}
 \le A_p\|f\|_{L^p(\R^d)}\qquad(d\ge1).
\]
This is the question in the January 1, 2027 ProofAtlas entry \emph{Sharp Constant in Stein's Vector Riesz-Transform Inequality}, ranked 465 in that edition \cite{Atlas}.

\newpage
\begin{thm}[Exact series]\label{main}
For $1<p<\infty$ and every $k\ge1$, the finite expressions $L_j$ in Section~\ref{sec:terms} satisfy
\begin{equation}\label{series}
 \boxed{\displaystyle A_p=L_1+\sum_{j=1}^\infty (L_{j+1}-L_j)},\qquad
 L_j\le A_p\le(1+2^{-j-2})L_j.
\end{equation}
The series converges absolutely. With any positive integer $d$ fixed in place of the dimension prescribed there, both assertions hold with $S_d$ in place of $A_p$. For each $j$ and $\varepsilon>0$ there is a nonzero Schwartz input in the chosen dimension with ratio at least $L_j-\varepsilon$.
\end{thm}

At $p=2$ Plancherel gives $S_d=A_2=1$ directly. For other exponents, even a dense list of test functions would give a series by telescoping successive records. Such a construction alone gives no rule for when to stop. In \eqref{series}, the number of terms giving any requested relative precision is specified in advance. Every term uses bounded sums, elementary functions, maxima and integer roundings. No sharp norm, unknown solution of a majorant problem or test for convergence enters a term.

\paragraph{Why an upper estimate is possible.}
Restricting a periodic Riesz transform to cell averages gives one finite matrix. On a tree we apply that same matrix to each family of children and add the answers along branches. Separated frequencies show that every finite tree has norm at most $S_d$. In the reverse direction, translating the grids turns the tree into a Fourier multiplier. Averaging over orientations and scales leaves only one scalar to estimate. The main part of its defining integral comes from frequencies that oscillate many times in a parent cube but very little in a child. A large subdivision ratio makes this part account for almost all of the integral.

The tree still has arbitrarily many levels. Our second step converts information at a single finite depth into a Bellman inequality valid for one step from \emph{every} state. Simply averaging the finite Bellman functions leaves a small additive error, which can accumulate indefinitely. We turn that error into a fixed fraction of the increase of a convex function. The increases telescope, regardless of the number of levels.

\subsection{Relation to earlier work}
\paragraph{The question and the proposed answer.}
Ba\~nuelos \cite[Problem 6, (3.4.14) in the linked version]{Ban} asks for the best constant and then proposes the Pichorides value. Theorem~\ref{main} answers the first question. See also \cite[\S5, especially Remark 5.1]{Cotlar} for the distinction between scalar conventions. Pichorides \cite{Pich} found the sharp one-dimensional constant $C_p$, and Iwaniec and Martin \cite{IM} obtained this constant for each Riesz coordinate. The strict inequality $S_d>C_p$ for real inputs, $d\ge2$ and $p\ne2$ was established independently by Domelevo and Petermichl \cite{DP} and Ba\~nuelos and Os\k{e}kowski \cite[Theorem 1.1]{BO}. The latter also credit Y.~Huang with an independent proof \cite[\S1 and reference 33]{BO}. 

For $p\ge3$ the radial norm equals $C_p$ by the Bessel conjugate operator result \cite{Bessel} and the radial identification in \cite[(8.7)--(8.8)]{BO}. Our lower examples allow several directions.

\paragraph{Earlier formulas and bounds.}
The probabilistic representation by Gundy and Varopoulos \cite{GV} and sharp martingale inequalities such as those of Ba\~nuelos and Wang \cite{BW} connect the Riesz transforms to stochastic integrals. The issue in a sharp vector estimate is how much is lost in comparing two different classes of functions or processes. In a different direction, discrete singular integrals can realize sharp component norms \cite[\S\S6 and 9]{BKK}. A close precedent for an exact identity involving the full vector is \cite[Proposition 9.2, Remark 9.3 and (9.7)]{BO}. For rational $p\ge3$ the planar identity involves the discrete Hilbert transform of a sequence obtained from the angular data of the least Bellman majorant. Remark 9.3 explains the higher-dimensional version. Independent evaluation of those data is a further problem. In our construction the Bellman functions enter only in proving the error bound. The formula itself contains none of their values.

\paragraph{Dyadic comparisons.}
Domelevo and Petermichl \cite[Theorem 1]{DPI}, \cite[Theorem 2]{DPII} compare a dyadic vector with the continuous vector in both directions, one with constant one and the other with a universal factor. Their model assigns coordinates to classes of generations. Here every generation carries all coordinates of the same cell compression. For that particular model we obtain an upper comparison by the continuous norm with factor one and a reverse comparison with loss tending to zero as the number of children increases. The proof combines separated frequencies \cite{GMS} with averaging over grids \cite{PTV}. The quantitative estimate for the coefficient in Proposition~\ref{recover} lets us prescribe the subdivision ratio.

\paragraph{Finite iteration and majorants.}
The use of a function dominating the payoff and decreasing in conditional expectation goes back to Burkholder's sharp martingale inequalities \cite{Burk}. For related homogeneous envelopes in Fourier analysis see \cite[\S2]{HKV}. Finite iteration and fixed points in martingale optimization are developed in \cite[Lemma 3.1 and Theorem 3.3]{BN}. Stolyarov \cite[preprint, (2.1) and Lemmas 3.4 and 3.9]{Stol} uses a linear action on the children of a regular filtration for a fractional martingale transform. Our transform has no decay with generation. We require a prescribed depth at which the finite optimization already controls the infinite horizon.

Regularizing a Bellman function is also an established technique. Compare the derivative bounds of Carbonaro and Dragi\v{c}evi\'c \cite[Theorem 9]{CD}, the midpoint argument of Domelevo and Petermichl \cite[Lemma 2 and proof of Theorem 5]{DP2}, and the heat-flow argument of Kova\v{c} and \v{S}kreb \cite{KS}. Here the finite iteration starts with an additive error independent of the step size. Theorem~\ref{depththm} converts it to an exact inequality by three estimates. Prescribing one child bounds a local affine remainder. Smoothing then controls joint derivatives in the center and radius. Finally the increase of $|z|^p$ pays for the change in radius, including at steps that end at zero.

\section{The finite expressions}\label{sec:terms}
We specify the partial sum first, so the size of every finite set is clear before any limiting argument. Logarithms are natural. Fix $j\ge1$ and set
\begin{equation}\label{dim}
 \eta=2^{-j-6},\quad p'=\frac p{p-1},\quad
 \ell=\lceil p'/2\rceil,\qquad d=\left\lceil\frac{\ell+2}{\eta}\right\rceil .
\end{equation}
For the fixed-dimension version simply supply $d$ instead. Next put
\[
 q=\lceil \exp(200d/\eta)\rceil,\quad I=\{0,\ldots,q-1\}^d,\quad b=q^d,
 \quad m=k(d+1),\qquad U=2kd(p+p').
\]
Here $b$ counts the children of a vertex and $m$ is the dimension of an input-output pair.

\paragraph{Depth.}
The following choice works over the entire range of exponents. The sizes leave slack in the derivative estimates.
\begin{equation}\label{depth}
\begin{aligned}
 s&=\min(p,2),\qquad \alpha=s-1,\qquad c=p\min(1,p-1)16^{-p-2},\\
 D_0&=[100(p+1)(U+6)]^{4p+8},\qquad R_0=2^{p+4}D_0/\eta,\\
 H_0&=10D_0(1+R_0)^p,\quad K=10^{3m+30},\\
 J_0&=10^5 b^2H_0K,\qquad J=10^{p+5}J_0,\\
 \rho&=\min\left\{\frac1{100b},
 \left(\frac{\eta}{2^{p+2}(H_0+3bJ/c)}\right)^{1/\alpha}\right\},
 \qquad N=\lceil\rho^{-12}\rceil .
\end{aligned}
\end{equation}

\paragraph{Matrix.}
Let $B=\lceil 4Ndbq/\eta\rceil$ and $\sinc(t)=\sin(\pi t)/(\pi t)$, with $\sinc(0)=1$. For $a,h\in I$ use the real column vectors
\begin{equation}\label{matrix}
 W^B_{ah}=\frac1b
 \sum_{\substack{n\in\Z^d\\0<|n|_\infty\le B}}
 \frac n{|n|}\sin\left(\frac{2\pi n\cdot(a-h)}q\right)
 \prod_{\nu=1}^d\sinc^2(n_\nu/q).
\end{equation}
A superscript $B$ indicates a frequency cutoff. For any matrix $V$ of this type, $(Vx)_a=\sum_h V_{ah}\otimes x_h$, where $v\otimes x$ has rows $v_\nu x$.

\paragraph{Arrays.}
For an array $x=(x_w)_{w\in I^n}$ in $\R^k$, let $x_v$ at a shorter word $v$ be the average over completions of $v$. In particular $x_\varnothing$ is the global mean. Write $w_{<t}=w_1\cdots w_{t-1}$. Define
\begin{equation}\label{tree}
 (T_n(V)x)_w=\sum_{t=1}^n\sum_{h\in I}
 V_{w_t h}\otimes x_{w_{<t}h}.
\end{equation}
For instance, when $n=2$ the value at $(a,h)$ is
$\sum_r V_{ar}\otimes (b^{-1}\sum_s x_{rs})+\sum_s V_{hs}\otimes x_{as}$.
The norm ratio is unchanged if counting measure on words is normalized to a probability measure.

\paragraph{Partial sum.}
For $n=N$ put
\[
 a_0=kb^N,\quad H=\lceil 2a_0/\eta\rceil,\qquad
 \X=\{-H,\ldots,H\}^{a_0}\setminus\{0\},\qquad
 \tau=\left\lceil\frac{a_0\log(2H+1)}{\eta}\right\rceil .
\]
Group the coordinates into $k$-vectors and use $\|x\|_p^p=\sum_w|x_w|^p$ on either side of the transform. Our expression is
\begin{equation}\label{term}
 \boxed{\displaystyle
 L_j=\max\left\{1,\frac1{1+\eta}
 \left(\frac1{|\X|}\sum_{x\in\X}
 \left(\frac{\|T_N(W^B)x\|_p}{\|x\|_p}\right)^\tau
 \right)^{1/\tau}\right\}.}
\end{equation}
One may replace the power mean by the largest of the norm ratios. One may also take successive maxima of $L_1,\ldots,L_j$ to obtain a series with nonnegative terms. Neither change affects the error bound.

\subsection*{Guide to the estimates}
Write $W$ for \eqref{matrix} without the cutoff, $M_n=\|T_n(W)\|_{p\to p}$, $M_0=0$ and $\M=\sup_n M_n$. The following inequalities explain the role of each parameter.
\begin{center}
\renewcommand{\arraystretch}{1.34}
\begin{tabular}{@{}lll@{}}
\toprule
Choice & Section & Bound\\
\midrule
Dimension $d$ & \ref{sec:dim} & $S_d\le A_p\le(1+\eta)S_d/(1-\eta)$\\
Subdivision $q$ & \ref{sec:tree}--\ref{sec:grid} & $(1-\eta)S_d\le\M\le S_d$\\
Depth $N$ & \ref{sec:bell}--\ref{sec:smooth} & $\M^p\le(M_N^p+2\eta)/(1-\eta)$\\
Cutoff $B$ & \ref{sec:finish} & $\|T_N(W^B)-T_N(W)\|_{p\to p}\le\eta$\\
Mesh $H$, power $\tau$ & \ref{sec:finish} &
 $L_j\le S_d,\quad M_N\le\big(\frac{1+\eta}{1-3\eta}+\eta\big)L_j$\\
\bottomrule
\end{tabular}
\end{center}
Only the last two rows involve approximating a finite matrix norm. We use $U$ solely as a crude bound for $S_d$ in the proof of the depth estimate.

\section{How many dimensions suffice?}\label{sec:dim}
We first give a quantitative form of the approximation $S_d\uparrow A_p$. Pisier's Gaussian approach \cite[\S1]{Pisier} and the moment estimate in \cite[(2.23)]{DGM} motivate using several Gaussian directions simultaneously. The number of rows of a random matrix will be our comparison dimension.

The only sharp inequality we use as input can be replaced by any explicit sufficiently large Hilbert transform bound. By Pichorides \cite{Pich}, in the normalization of \cite[Theorem 2.1]{BO}, the real Hilbert transform has norm
\[
 C_p=\cot\left(\frac{\pi}{2\max(p,p')}\right)\le p+p'.
\]
For $\theta$ uniform on the unit sphere let $H_\theta$ denote the Hilbert transform along lines in direction $\theta$. Comparing symbols gives
\[
 R_\nu f=\frac{\E_\theta[\theta_\nu H_\theta f]}{\E_\theta|\theta_\nu|}.
\]
Indeed $\E_\theta[\theta\,\operatorname{sgn}(\xi\cdot\theta)]$ is parallel to $\xi$, with projection $\E|\theta_1|$ in its direction. Fubini and Minkowski, followed by summation over rows and input components, give $S_d\le kd C_p\le U$. For the method of rotations see \cite{CZ,IM,DR}.

\begin{prop}\label{proj}
For $\ell$ as in \eqref{dim}, and any $d\ge2$,
\[
 S_d\le A_p\le \frac{\exp((\ell-1)/(2d))}{1-1/d}\,S_d .
\]
In particular the choice \eqref{dim} gives $A_p\le(1+\eta)S_d/(1-\eta)$.
\end{prop}
\begin{proof}
First $S_D\le S_d$ if $D<d$. In the extra variables use a nonzero real Schwartz factor $\psi(t y)$ with $t>0$. After rescaling, the symbol on the Schwartz input $f(x)\psi(y)$ is $-i(\xi,t\zeta)/|(\xi,t\zeta)|$. As $t\downarrow0$ this converges almost everywhere to the smaller symbol padded with zeros. Plancherel gives $L^2$ convergence. Fatou along an almost everywhere convergent subsequence, followed by cancellation of $\|\psi\|_p$, proves the assertion by density. Compare \cite[(2.5)]{BO}.

Take $D\ge d$ and a $d\times D$ matrix $G$ of independent real normal entries of variance $1/d$ and mean zero. Almost surely $G$ has full row rank. For every such $G$ the multiplier $R_G$ with symbol $-iG\xi/|G\xi|$ has norm at most $S_d$. Complete the rows to an invertible frequency change of variables and apply the $d$-dimensional estimate in the first $d$ variables with the others as parameters. The Jacobian cancels in the ratio.

Write $Z$ for the length of a standard normal vector in $\R^d$ divided by $\sqrt d$ and let $\mu=\E Z$. Rotational invariance in $\R^D$ and the inner product with $\xi$ give
\begin{equation}\label{random}
 \E_G\frac{G^{\mathsf T}G\xi}{|G\xi|}=\mu\frac{\xi}{|\xi|}\qquad(\xi\ne0).
\end{equation}
The integrand has length at most $\|G\|_{\rm op}$. Thus for Schwartz $f$ and a $D\times k$ test field $g$, Plancherel and Fubini give
\[
 \mu\left|\int Rf\cdot g\right|
 =\left|\E_G\int R_G f\cdot Gg\right|
 \le S_d\|f\|_p\left(\E_G\|Gg\|_{p'}^{p'}\right)^{1/p'} .
\]
Here $R$ acts in dimension $D$ and the dot denotes the real matrix inner product.

For a fixed nonzero matrix $g(x)$, the ratio $|Gg(x)|^2/|g(x)|^2$ is a weighted average of variables of law $Z^2$. The weights are the fractions of squared length contributed by the nonzero columns. The variables can be dependent. Jensen with exponent $\ell$ and $p'\le 2\ell$ give
\[
 (\E_G|Gg(x)|^{p'})^{1/p'}\le |g(x)|(\E Z^{2\ell})^{1/(2\ell)} .
\]
By integration and duality, $\mu S_D\le S_d(\E Z^{2\ell})^{1/(2\ell)}$. Gaussian integration in polar coordinates gives
\[
 \E Z^{2\ell}=\prod_{r=0}^{\ell-1}(1+2r/d)\le e^{\ell(\ell-1)/d},
 \qquad 2(1-\mu)=\E(Z-1)^2\le \E(Z^2-1)^2=2/d .
\]
Take the supremum in $D$. In \eqref{dim} we have $1/d\le\eta$ and $(\ell-1)/(2d)\le\eta/2\le\log(1+\eta)$.
\end{proof}

\begin{cor}\label{real}
For $1<p\le2$ the constants in \eqref{defS} are independent of $k$.
\end{cor}
\begin{proof}
For a standard Gaussian column $g$ in $\R^k$ apply the real scalar bound to $f\cdot g$. Its expected input norm to power $p$ is $\E|g_1|^p\|f\|_p^p$. For each output matrix $Y$, orthogonal diagonalization gives $|Yg|^2$ the law of $\sum_i\lambda_i g_i^2$ with $\lambda_i\ge0$ and $\sum_i\lambda_i=|Y|^2$. Concavity of the power $p/2$ gives $\E|Yg|^p\ge |Y|^p\E|g_1|^p$. Integrate with $Y=Rf$ and cancel. The opposite bound follows by using just one component.
\end{proof}

We make no identification of different $k$ for $p>2$. The vector of the two planar transforms on complex data should also be distinguished from their scalar complex combination $R_1+iR_2$, studied for example in \cite{CDK}.

\section{From Euclidean space to one tree}\label{sec:tree}
Use normalized measure on $\T^d=\R^d/\Z^d$ and denote by $\Rp$ the multiplier with symbol $-in/|n|$ at nonzero integer frequencies and zero at the origin. We need to retain the initial mean in a martingale estimate. Subtracting a constant from the input could increase its norm. We therefore give the details of transference at zero.

\begin{lem}[Successive variables]\label{transfer}
On $(\T^d)^n$ let $\mathcal R_n$ kill constants and multiply a character of frequency $(h_1,\ldots,h_n)\ne0$ by $-ih_r/|h_r|$, where $r=\max\{t:h_t\ne0\}$. Then
\[
 \|\mathcal R_n F\|_p\le S_d\|F\|_p .
\]
This holds for arbitrary inputs, including those with nonzero mean.
\end{lem}
\begin{proof}
We use the restriction principle of de Leeuw \cite{dL} away from the origin. For a mean-zero trigonometric polynomial $f$ take a nonzero real Schwartz function $\psi$ whose Fourier transform is smooth and compactly supported. Apply the Euclidean inequality to $\psi(t x) f(x)$. On factoring out a carrier $e^{2\pi i h\cdot x}$ and rescaling the envelope, the output envelope has Fourier factor
\[
 -i\frac{h+t\xi}{|h+t\xi|}\,\widehat\psi(\xi).
\]
Since $h\ne0$, this converges in the smooth topology on a fixed compact support to $(-ih/|h|)\widehat\psi(\xi)$ as $t\downarrow0$. Thus the error in the physical envelope goes to zero in Schwartz space. For continuous periodic $a$,
\[
 t^d\int_{\R^d}|\psi(t x)|^p a(x)\,dx
 \longrightarrow \|\psi\|_p^p\int_{\T^d}a .
\]
This follows on characters by the Riemann--Lebesgue lemma and then by uniform approximation. Summing over the finitely many carriers proves the torus inequality for $f$. A cosine transforms to a sine in its own direction, so in particular $S_d\ge1$.

Now let $f$ have arbitrary mean $f_0$. Apply the preceding estimate to $\cos(2\pi x_1)f(Mx)$ for integers $M>1$. All frequencies $Mh\pm e_1$ are nonzero. As $M$ tends to infinity the corresponding input and output norms converge to the norms on two independent tori of
\begin{equation}\label{cosine}
 \begin{aligned}
 &\cos(2\pi x_1)f(u),\\
 &\cos(2\pi x_1)\Rp f(u)+\sin(2\pi x_1)e_1\otimes f_0 .
 \end{aligned}
\end{equation}
Indeed the symbols at each pair converge to the stated coefficients, and $(x,Mx)$ becomes equidistributed by testing characters. In the product space average the output with its reflection in $x_1$, keeping $u$ fixed. The sine disappears and the norm cannot increase. Cancelling the cosine norm proves the full one-variable assertion.

For several variables use the separated-frequency argument of Geiss, Montgomery-Smith and Saksman \cite[Lemma 3.3]{GMS}. See also \cite[\S2]{BOM} for even multipliers and \cite[Lemma 2.3]{BO} for the planar setting. In a trigonometric polynomial substitute
\[
 (x,Mx,\ldots,M^{n-1}x).
\]
Every nonzero frequency list gives a nonzero vector polynomial in $M$ with leading coefficient $h_r$. Hence its normalized direction tends to $h_r/|h_r|$. The same observation gives equidistribution by testing characters. Apply the full torus estimate and let $M$ tend to infinity, retaining the zero symbol on the constant term. Density proves the lemma.
\end{proof}

\subsection{Cell compression}
Let $P$ be conditional expectation onto the cells $Q_a=(a+[0,1)^d)/q$ on the torus. The matrix of $P\Rp P$ on cell values is exactly $W$. Indeed
\[
 \widehat{\mathbf 1}_{Q_h}(n)
 = b^{-1} e^{-2\pi i n\cdot(h+\mathbf1/2)/q}
 \prod_\nu\sinc(n_\nu/q).
\]
Multiply by the symbol and by $b\,\overline{\widehat{\mathbf 1}_{Q_a}(n)}$ to take the output average. The center offsets cancel and pairing opposite frequencies gives the positive sine in \eqref{matrix}. Absolute convergence follows by Parseval. In particular $W$ kills constant arrays, has mean-zero output and has Euclidean operator norm at most one by Plancherel. The complex notation here only identifies the matrix of a real operator.

\begin{prop}\label{lower}
The norms $M_n$ are nondecreasing and $\M\le S_d$.
\end{prop}
\begin{proof}
An unused last letter gives monotonicity since $W$ kills constants. Represent the terminal array as a function of the cell labels of $n$ independent torus variables. Its conditional differences are $x_{w_{\le t}}-x_{w_{<t}}$, where $w_{\le t}$ is the prefix of length $t$. Each depends only on variables through $t$ and has mean zero in variable $t$. Lemma~\ref{transfer} acts on it by $\Rp$ in that variable alone. To justify this for step functions, approximate by polynomials in the first $t$ variables and subtract their means in the last variable. Project the entire output onto the product cells. The projection implements $W$ at every node, and the subtracted parent values make no contribution. This gives \eqref{tree} by a single contraction following $\mathcal R_n$.
\end{proof}

\subsection{Prescribing a step at one child}
At a vertex a possible increment of the input-output pair has the form
\begin{equation}\label{step}
 u_a=(v_a,(Wv)_a),\qquad \sum_{a\in I}v_a=0.
\end{equation}
Its mean is zero in both components. Write $\av{\cdot}$ for uniform averaging over $a\in I$.

\begin{lem}\label{child}
Given any $w\in\R^m$, there is a step \eqref{step} with $u_0=w$ and $\max_a |u_a|\le10\sqrt b\,|w|$.
\end{lem}
\begin{proof}
Consider $\chi_\nu(a)=\exp(2\pi i a_\nu/q)$. Translation invariance on cell labels makes this a discrete Fourier mode of $W$. Its multiplier is $-i\beta e_\nu$ with $\beta$ real, independent of $\nu$. Indeed the associated step function depends only on coordinate $\nu$, and pairing it with its transform gives a sum of purely imaginary symbols with real weights. Its $L^2$ distance from $e^{2\pi i x_\nu}$ is at most $2\pi/q$. Comparing both factors of the pairing using Plancherel gives $|\beta-1|\le4\pi/q$. Thus $1/2\le\beta\le1$.

For $w=(x,y)$ with rows $y_\nu$ take
\[
 v_a=x\cos(2\pi a_1/q)-\beta^{-1}\sum_{\nu=1}^d y_\nu\sin(2\pi a_\nu/q).
\]
At zero its value is $x$ and the transformed value is $y$. At every child the input has length at most $|x|+2\sqrt d\,|y|$ and the output has length at most $|x|+|y|$. Use $b\ge d$.
\end{proof}

\section{Recovering the multiplier from the tree}\label{sec:grid}
In a representation by averaged shifts the size of the coefficient matters for sharp constants. We use the strategy of Petermichl, Treil and Volberg \cite[Theorems 3.3 and 3.4]{PTV}, with the shifts replaced by the compression just constructed. Weak convergence on test functions suffices here. For stronger convergence in a Hilbert transform representation see \cite{Hyt}.

\begin{prop}\label{recover}
For the matrix on $q^d$ cells,
\[
 \left(1-\frac{200d}{\log q}\right) S_d\le \M.
\]
In particular $(1-\eta)S_d\le \M$ for our choice of $q$.
\end{prop}
\begin{proof}
On each cube of side $a$ in a grid, average on its $q^d$ children, apply $W$, and return the resulting values on the children. For now take side lengths $a=tq^h$, $-L\le h\le L$, for fixed $1\le t<q$. All grids have a common origin, so the cubes are nested. The sum of these operators has norm at most $M_{2L+1}$ by applying \eqref{tree} separately inside each largest cube after averaging the input on the smallest children.

\paragraph{Translation average.}
Translate the common origin uniformly modulo the largest grid. This also makes it uniform modulo each smaller grid. At side $a$ the averaged operator is translation invariant with symbol $v(a\xi)$, where, on the unit cube,
\begin{equation}\label{v}
 e_u(x)=e^{2\pi i u\cdot x},\qquad
 v(u)=\int_{[0,1)^d}\overline{P e_u}\,\Rp(Pe_u).
\end{equation}
Here $u$ need not be integral. The function on the half-open cube specifies a periodic $L^2$ function. To verify the symbol, on a unit parent the integral kernel is $bW_{rh}$ for output cell $r$ and input cell $h$. For a plane wave divide the output by the incoming phase at the observation point. Averaging the point's relative position over its parent gives $\int\overline{e_u}\,P\Rp P e_u$, equal to \eqref{v}. Scaling gives $u=a\xi$. This argument is valid for the kernel because at fixed side it is bounded, of finite range and uniformly integrable in the input variable. No $L^p$ test on a plane wave is required. By Fourier expansion $v$ is purely imaginary.

\paragraph{Rotation and scale averages.}
Use normalized Haar measure on $O(d)$, rotating the output back, and use $dt/(t\log q)$ on $[1,q)$. These averages preserve the norm bound $\M$. For $\xi\ne0$ the symbol becomes
\[
 \frac{1}{\log q}\int_{q^{-L}|\xi|}^{q^{L+1}|\xi|}
 \E_O\big[O^{\mathsf T}v(rO\xi/|\xi|)\big]\,\frac{dr}{r}.
\]
The expectation is parallel to $\xi$ by invariance under its stabilizer. Its component along $\xi/|\xi|$ is $\E_\theta[\theta\cdot v(r\theta)]$ for a uniform unit vector $\theta$. This holds also for $d=1$. The dot product with the symbol is bilinear. Thus the proposed limit is $-i\gamma\xi/|\xi|$ with
\begin{equation}\label{gamma}
 \gamma=\frac1{\log q}\int_0^\infty
 \E_\theta[i\theta\cdot v(r\theta)]\,\frac{dr}{r}.
\end{equation}

For all directions we have
\begin{equation}\label{tails}
 |v(r\theta)|\le
 \begin{cases}
  4\pi^2 d r^2,&0<r<1,\\
  1,&1\le r\le q,\\
  dq^2/r^2,&r>q .
 \end{cases}
\end{equation}
Indeed $\Rp$ kills constants and has mean-zero output, so at small $r$ replace $e_{r\theta}$ by $e_{r\theta}-1$ in both factors and use $L^2$ contractivity. In general $|v|\le\|P e_{r\theta}\|_2^2\le1$. At large $r$ the average on a cell has a sinc factor of modulus at most $\sqrt d\,q/r$ in a coordinate with $|\theta_\nu|\ge1/\sqrt d$. The integrable bounds in \eqref{tails} prove convergence in Schwartz pairings by dominated convergence on the Fourier side. Passing the uniform norm bound to these pairings yields
\begin{equation}\label{scalar}
 |\gamma|S_d\le \M.
\end{equation}

\paragraph{Estimating the coefficient.}
On $1\le r\le q$, removing both $P$'s changes $v(r\theta)$ by at most $4\pi\sqrt d\,r/q$. Indeed the within-cell oscillation is at most $2\pi\sqrt d\,r/q$ and both factors have norm at most one. Without the projections, expansion on the torus gives the expectation of $-i\,n/|n|$ (zero at $n=0$) under the probability weights
\[
 \mathbb P(n)=\prod_{\nu=1}^d\sinc^2(n_\nu-r\theta_\nu),\qquad n\in\Z^d .
\]
The total mass is one by Parseval.

A first absolute moment need not be finite. Instead, for any real $u$ use
\[
 \sum_{h\in\Z}|h-u|^{1/2}\sinc^2(h-u)\le
 1+\sum_{l=1}^\infty \frac{4}{\pi^2 l^{3/2}} \le 10 .
\]
Deviations less than one cost at most one. For deviations in $[l,l+1)$ there are at most two integers and $\sinc^2(h-u)\le1/(\pi^2l^2)$. Hence $\E|n-r\theta|^{1/2}\le10d$. Normalization of nonzero vectors and the trivial bound two give
\[
 \left|\frac n{|n|}-\theta\right|
 \le 2\min(1,|n-r\theta|/r)
 \le 2(|n-r\theta|/r)^{1/2},
\]
including $n=0$ with our convention. Thus on the central interval the integrand before $dr/r$ in \eqref{gamma}, apart from $1/\log q$, differs from one by at most $4\pi\sqrt d\,r/q+20d/\sqrt r$. Integrating this and using \eqref{tails} on the two remaining intervals gives
\[
 |\gamma-1|\le
 \frac{2\pi^2d+d/2+4\pi\sqrt d+40d}{\log q}
 \le\frac{200d}{\log q}.
\]
Together with \eqref{scalar} this proves the proposition.
\end{proof}

\section{A finite-depth theorem}\label{sec:bell}
The next result isolates the step where an unbounded number of scales is replaced by an explicit finite depth. For this section and the next, allow any finite-dimensional real Euclidean input and output spaces $E$ and $F_0$, with $m=\dim(E\oplus F_0)$. On an alphabet $I$ of size $b\ge2$ with a distinguished letter $0$, take a linear map
\[
 W:E^I\longrightarrow F_0^I
\]
that kills constants and has mean-zero output. In \eqref{tree} replace the inner sum by the corresponding child value of $W$ applied to the array of child means. Define $M_n,\M$ as before. A step is any tuple as in \eqref{step}. A strategy chooses one step at each nonterminal vertex and then follows uniform independent letters.

\begin{thm}[Finite depth and a homogeneous majorant]\label{depththm}
Suppose that for every $w\in E\oplus F_0$ there is a step with $u_0=w$ and $\max_a|u_a|\le10\sqrt b\,|w|$. Given $U\ge1$, $0<\eta\le1/128$ and $1<p<\infty$, use \eqref{depth}. If $M_N\le U$, then
\begin{equation}\label{bounddepth}
 \M^p\le\frac{M_N^p+2\eta}{1-\eta}.
\end{equation}
In fact there is a continuous, positively $p$-homogeneous function $Q$ on $E\oplus F_0$, of class $C^3$ off the origin, such that for every $z=(x,y)$ and every step,
\begin{equation}\label{Q}
 \begin{aligned}
 Q(x,0)&\le0,\qquad \av{Q(z+u_a)}\le Q(z),\\
 Q(x,y)&\ge (1-\eta)|y|^p-(M_N^p+2\eta)|x|^p .
 \end{aligned}
\end{equation}
\end{thm}

The depth depends only on $p,\eta,b,m,U$. In particular a bound at unbounded depth is unnecessary as a hypothesis. For the Riesz matrix, Proposition~\ref{lower} and Lemma~\ref{child} verify both assumptions. The example $w=(0,y)$ with $y\ne0$ also shows why a pointwise bound of each output increment by a multiple of the simultaneous input increment would fail.

\subsection{The finite optimization problems}
Write $(X,Y)$ for the cumulative increments of an $i$-level strategy. These are random variables on the leaves with uniform probability. The successive input increments have conditional mean zero. Consequently they are precisely the conditional differences of $X$, which has mean zero, and $Y=T_i(W)X$. Conversely every mean-zero terminal input determines such a strategy by conditional averaging. For a constant initial input $x$, $T_i(W)(x+X)=Y$. Thus
\begin{equation}\label{offset}
 \|Y\|_p\le M_i\|x+X\|_p\qquad\text{for every }x\in E.
\end{equation}
This use of the norm on all terminal inputs will control the entire input axis.

Set
\[
 C=M_N^p+\eta,\quad P_0(x,y)=|y|^p-C|x|^p,
 \quad B_i(z)=\sup_{\text{strategies of length }i}\E P_0(z+(X,Y))
\]
for $0\le i\le N$. Then $B_0=P_0$. Each $B_i$ is positively homogeneous of degree $p$ by scaling strategies. The zero strategy yields $B_i\ge P_0$, and \eqref{offset} gives $B_i(x,0)\le0$ by monotonicity of $M_i$. In particular $B_i(0)=0$. Form the average
\[
 F(z)=\frac1N\sum_{i=0}^{N-1} B_i(z).
\]
We next give uniform bounds on these functions, including a lower affine support estimate. We will need no differentiability of the supremum.

\begin{lem}\label{local}
All the suprema are attained. On $|z|\le4$, the functions $B_i,F$ have absolute value and Lipschitz constant at most $H_0$. At each such $z$ there is a vector $g_z$ of length at most $H_0$ such that
\begin{equation}\label{support}
 F(z+w)\ge F(z)+g_z\cdot w-H_0|w|^s\qquad(|z+w|\le4).
\end{equation}
\end{lem}
\begin{proof}
Let $t=\|X\|_p$. At zero the expected payoff is at most $-\eta t^p$, by \eqref{offset} with $x=0$. Translation to $z$ costs at most
\[
 4p[(Ut+4)^{p-1}+C(t+4)^{p-1}]\le D_0(1+t)^{p-1}
\]
by the mean value bound and H\"older's inequality. Since $C\le U^p+1$, for $t>R_0$ the translated payoff is at most
\[
 t^{p-1}(-\eta t+2^{p-1}D_0)<-D_0<-4^p C .
\]
The zero strategy does better. The ball $t\le R_0$ in the finite-dimensional space of mean-zero terminal arrays is compact, and the payoff is continuous there. This proves attainment on the ball of states, hence everywhere by homogeneity.

For any Euclidean vectors $v,h$ the first-order Taylor remainder of $|v|^p$ is bounded in absolute value by
\begin{equation}\label{power}
 10(p+1)^2(|v|+|h|)^{p-s}|h|^s
\end{equation}
with zero remainder for $h=0$. For $p\ge2$ integrate the Hessian, whose norm at $v\ne0$ is $p(p-1)|v|^{p-2}$. For $p<2$ and $|v|\ge2|h|>0$, the Hessian along the segment has norm at most $p|h|^{p-2}$. Otherwise bound the three terms separately using $|v|<2|h|$.

For any strategy with $t\le R_0$ the absolute value, gradient length and coefficient of $|w|^s$ in the remainder of its expected payoff on the state ball are each bounded by
\[
 10(p+1)^2(1+C)(U+12)^p(1+R_0)^p\le H_0 .
\]
Indeed $|w|\le8$, and either translated component length plus $|w|$ has $L^p$ norm at most $(U+12)(1+R_0)$. Use \eqref{power} and H\"older, then $U+12\le2(U+6)$ and $1+C\le3(U+6)^p$. Comparing at a maximizer for the larger value gives the Lipschitz assertion. For \eqref{support} choose a maximizer for each $B_i(z)$ and use the same strategy at $z+w$. Take $g_z$ to be the average of the corresponding gradients at $z$.
\end{proof}

\subsection{The defect and its local consequence}
Choose a first step and then optimize separately at each child. The resulting strategy shows $\av{B_i(z+u_a)}\le B_{i+1}(z)$. Summing over $i$ cancels the intermediate terms.
\begin{equation}\label{defect}
 \av{F(z+u_a)}-F(z)
 \le\frac{B_N(z)-B_0(z)}{N}\le\frac{2H_0}N
 \qquad(|z|\le4).
\end{equation}
There is no restriction on the size of the step. It is the bound at the parent alone that enters the right side.

\begin{lem}\label{affine}
For $|z|\le2$ and $|w|\le2\rho$ one has
\begin{equation}\label{approx}
 |F(z+w)-F(z)-g_z\cdot w|
 \le 2bH_0/N+bH_0(10\sqrt b\,|w|)^s .
\end{equation}
\end{lem}
\begin{proof}
Realize $u_0=w$ by the step in the hypothesis of Theorem~\ref{depththm}. All endpoints have norm at most $2+20\sqrt b\,\rho<4$. Subtract the affine function in \eqref{support} at every child. The linear terms sum to zero, so \eqref{defect} bounds the sum of the residuals by $2bH_0/N$. Each residual except the one at zero is at least $-H_0(10\sqrt b\,|w|)^s$ by \eqref{support}. This proves the upper estimate at zero. The lower estimate there follows directly from \eqref{support}.
\end{proof}

The order $s>1$ in \eqref{approx} will matter. A Lipschitz error alone would give a second derivative bound of order $\rho^{-1}$ after smoothing. The factor $\rho$ gained by varying the smoothing radius would then be entirely lost.

\section{Smoothing and the convexity correction}\label{sec:smooth}
Let $\phi(v)=c_m(1-|v|^2)_+^5$ on $\R^m$, where $c_m$ gives total mass one. Define
\[
 G(z,r)=\int F(z+rv)\phi(v)\,dv,\qquad
 \B(z)=G(z,\rho|z|).
\]
This includes $G(z,0)=F(z)$. The function $\B$ is positively $p$-homogeneous, continuous everywhere and $C^3$ off zero. By Lemma~\ref{local} on the unit sphere, followed by scaling,
\begin{equation}\label{value}
 |\B(z)-F(z)|\le H_0\rho|z|^p.
\end{equation}
Fixed-radius convolution preserves the additive estimate \eqref{defect}. Varying the radius restores homogeneity. We must quantify the price of doing both.

\begin{lem}[Joint derivatives]\label{joint}
For $\tfrac12\le|z|\le\tfrac32$ and $\rho/2\le r\le2\rho$,
\begin{equation}\label{der}
 |G_r|\le H_0,\qquad \|D^2G\|\le J_0\rho^{s-2},\qquad
 \|D^3G\|\le8KH_0\rho^{-3}.
\end{equation}
The derivatives in the last two estimates are in the joint variables $(z,r)$ with Euclidean multilinear operator norms.
\end{lem}
\begin{proof}
The first bound follows from the Lipschitz estimate in the original integral. For $h=2,3$ and joint unit directions $e_1,\ldots,e_h$, the kernel satisfies
\[
 \int\left|D_{e_1}\cdots D_{e_h}\big[r^{-m}\phi((u-z)/r)\big]\right|du
 \le Kr^{-h}.
\]
To see this, translate and scale the point of evaluation to $(0,1)$, which leaves the factor $r^{-h}$ after integration. For a fixed interior $u$ use the analytic extension of the interior expression, with the square of length interpreted bilinearly. Perturb $(0,1)$ in each of the $h$ directions by a separate complex parameter of modulus at most $1/16$. The perturbed radius has modulus at least $13/16$ and the complex numerator vector has norm at most $19/16$. The factor raised to the fifth power has modulus before exponentiation at most $1+(19/13)^2<10$. Cauchy's estimate bounds the mixed derivative by $c_m16^3 2^m10^5$. The real kernel is $C^4$ across the support boundary, so no boundary terms occur. Finally $c_m$ times the unit ball volume is at most $2^m(4/3)^5$ by integrating on the inner half-ball. This proves the bound with the stated $K$.

The kernel bound gives the third derivative estimate directly since the support lies within the ball in Lemma~\ref{local}. For second derivatives, fix the point under consideration and subtract the \emph{fixed} affine function $u\mapsto F(z)+g_z\cdot(u-z)$ from $F(u)$. Its convolution is affine in the center and independent of radius by symmetry. Thus this subtraction preserves every joint second derivative. On the support, Lemma~\ref{affine} bounds the residual by
\[
 2bH_0/N + bH_0(20\sqrt b\,\rho)^s\le402b^2H_0\rho^s
\]
since $N^{-1}\le\rho^{12}$ and $s\le2$. Multiply by $4K\rho^{-2}$ and use the definition of $J_0$.
\end{proof}

\begin{lem}[A size-dependent defect]\label{size}
Take $|z|=1$ and a step with $\max_a|u_a|=1$. For $t>0$ put
\[
 \omega(t)=
 \begin{cases}t^2,&0<t\le1/2,\\t^p,&t>1/2.\end{cases}
\]
Then
\begin{equation}\label{variable}
 \av{\B(z+tu_a)}-\B(z)\le J\rho^\alpha\omega(t).
\end{equation}
\end{lem}
\begin{proof}
First keep the radius fixed. The tuple $(tu_a)$ is admissible by linearity. Apply \eqref{defect} at each parent $z+\rho v$ and integrate against $\phi$. We obtain
\begin{equation}\label{fixed}
 D(t):=\av{G(z+tu_a,\rho)}-G(z,\rho)\le 2H_0/N .
\end{equation}

\paragraph{Very small steps.}
At $t_0=\rho^4$, expand to second order. The linear term vanishes on averaging, so Lemma~\ref{joint} and \eqref{fixed} imply
\[
 \tfrac12\av{D^2_{zz}G(z,\rho)[u_a,u_a]}
 \le \frac{2H_0}{Nt_0^2}+8KH_0\rho^{-3}t_0
 \le 10KH_0\rho .
\]
Expanding again at $0<t\le t_0$ gives $D(t)\le18KH_0\rho t^2$. For $t_0<t\le1/2$ this same bound follows directly from \eqref{fixed}, since $N^{-1}\le\rho^{12}\le\rho t^2$. The intermediate test at $t_0$ is what allows the fixed additive error to disappear even for arbitrarily small $t$.

\paragraph{Changing the radius for $t\le1/2$.}
Write $w_a=tu_a$ and $\Delta_a=\rho(|z+w_a|-1)$. We have
\[
 |\Delta_a|\le\rho t,\qquad |\av{\Delta_a}|\le\rho t^2 .
\]
Indeed the norm has Hessian bounded by two on the segments in question and the linear terms average to zero. Subtract $G_r(z,\rho)\Delta_a$ from the change at each endpoint. The remaining difference is
\[
 \int_0^{\Delta_a}\big[G_r(z+w_a,\rho+h)-G_r(z,\rho)\big]\,dh .
\]
All connecting segments lie in the range of Lemma~\ref{joint} and their lengths are at most $2t$. Hence the average cost of the radius change is bounded by
\[
 H_0\rho t^2+2J_0\rho^{s-1}t^2 .
\]
Together with the fixed-radius bound this gives \eqref{variable} for $t\le1/2$.

\paragraph{Large steps.}
For $t>1/2$, retain \eqref{fixed}. All arguments of $F$ at either radius have length at most $4(1+t)$. By scaling Lemma~\ref{local} the Lipschitz constant there is at most $H_0(1+t)^{p-1}$. Thus even at an endpoint equal to zero the radius change costs at most $H_0\rho(1+t)^p$. Since $1+t\le3t$ and $1\le2^pt^p$, we obtain
\[
 \av{\B(z+tu_a)}-\B(z)
 \le H_0(2^{p+1}\rho^{12}+3^p\rho)t^p\le J\rho^\alpha t^p .
 \qedhere
\]
\end{proof}

\begin{lem}\label{convex}
For $V(z)=|z|^p$ and $w\ne0$,
\begin{equation}\label{uniform}
 V(z+w)-V(z)-DV(z)w\ge c|w|^2(|z|+|w|)^{p-2}.
\end{equation}
Under the normalization of Lemma~\ref{size},
\[
 \av{V(z+tu_a)}-V(z)\ge\frac{c}{3b}\omega(t).
\]
\end{lem}
\begin{proof}
At $v\ne0$ the smallest Hessian eigenvalue is at least $p\min(1,p-1)|v|^{p-2}$. Integrate along $z+hw$ with weight $1-h$ on $[0,1]$. For $1<p<2$ the singularity at a possible zero is integrable and $|z+hw|\le |z|+|w|$ suffices. For $p\ge2$ set $L=|z|+|w|$. On a subset of $[0,1/2]$ of length at least $1/8$ we have $|z+hw|\ge L/16$. Indeed this holds throughout if $|w|<L/3$, and otherwise the bad interval has length at most $2(L/16)/|w|\le3/8$. Throughout $[0,1/2]$ the weight is at least $1/2$. This proves \eqref{uniform} with room to spare.

Apply \eqref{uniform} at a child of maximum length and use nonnegativity at the others. The linear terms cancel. The inequality $t^2(1+t)^{p-2}\ge\omega(t)/3$ follows from $1+t\le3/2$ in the small range and $1\le(1+t)/t\le3$ in the large range.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{depththm}]
Put
\[
 \delta=\frac{3bJ}{c}\rho^\alpha,\qquad Q=\B-\delta V .
\]
Lemmas~\ref{size} and \ref{convex} show $\av{Q(z+u_a)}\le Q(z)$ on the unit sphere for arbitrary steps, by taking $t$ to be their maximum length. A zero step is immediate. Scale both the state and the step to obtain the inequality at every nonzero state. For a fixed step take the limit as the parent tends to zero to include that state as well.

Since $3bJ/c\ge H_0$ and $\alpha\le1$, we have $\delta\ge H_0\rho$. Thus $F(x,0)\le0$ and \eqref{value} imply $Q(x,0)\le0$. At every state, $F\ge P_0$ gives
\[
 Q(z)\ge P_0(z)-(H_0\rho+\delta)|z|^p.
\]
By \eqref{depth}, $2^p(H_0\rho+\delta)\le\eta$, and $|z|^p\le2^p(|x|^p+|y|^p)$. This proves \eqref{Q}.

For any terminal array $x_f$ at any depth $n$, start the process at $(\E x_f,0)$ and take the conditional differences of $x_f$ as input increments. The terminal state is $(x_f,T_n(W)x_f)$. Iterating \eqref{Q} gives
\[
 (1-\eta)\E|T_n(W)x_f|^p-(M_N^p+2\eta)\E|x_f|^p
 \le \E Q(x_f,T_n(W)x_f)\le Q(\E x_f,0)\le0 .
\]
Take the supremum over arrays and depths to get \eqref{bounddepth}.
\end{proof}

\begin{cor}\label{poly}
For fixed $p,b,m,U$ the sufficient depth in \eqref{depth} is
$O_{p,b,m,U}(\eta^{-12(p+1)/\alpha})$ as $\eta\downarrow0$.
\end{cor}
\begin{proof}
Here $D_0,K,c$ are constant, $R_0=O(\eta^{-1})$ and $H_0,J_0,J=O(\eta^{-p})$. Substitute into $\rho^{-12}$.
\end{proof}
This statement holds with the alphabet fixed. In the dimension-independent series the alphabet itself grows rapidly with $j$.

\section{Finite sums and sharpness}\label{sec:finish}
Return to the matrix of Section~\ref{sec:tree}. We now replace its entries by finite Fourier sums and replace the remaining finite operator norm by \eqref{term}.

\begin{lem}\label{trunc}
Write $M^B=\|T_N(W^B)\|_{p\to p}$ and let $P_\tau$ be the power mean of the ratios in \eqref{term}. Then
\[
 \|T_N(W^B)-T_N(W)\|_{p\to p}\le\eta,\qquad
 (1-3\eta)M^B\le P_\tau\le M^B.
\]
\end{lem}
\begin{proof}
The weights $q^{-1}\sinc^2(n/q)$ on $\Z$ sum to one by Parseval for a cell indicator in one dimension. Their tail at $|n|>B$ is at most $2q/B$ by comparison with the integral of $t^{-2}$. The product measure and the union bound give
\[
 \max_{a,h}|W_{ah}-W^B_{ah}|\le 2dq/B.
\]
On one node a row of the error applied to an array $v$ has length at most $(2dq/B)\sum_h|v_h|$, hence at most $2dbq/B$ times the normalized $L^p$ norm of $v$. Averaging over nodes and using contraction of conditional expectation proves this same operator bound for a level. Summing gives $2Ndbq/B\le\eta/2$.

Choose a unit maximizing array for $M^B$ in the \emph{unnormalized} terminal norm. This exists by finite-dimensional compactness. Each coordinate has modulus at most one. Multiply by $H$, round to nearest integers and divide by $H$. The error in array norm is at most its scalar $\ell^1$ norm, hence at most $a_0/(2H)\le\eta$. The rounded array is nonzero and its norm ratio is at least $M^B(1-\eta)/(1+\eta)$. Before division it belongs to $\X$. Since $|\X|^{-1/\tau}\ge e^{-\eta}$, one such term gives
\[
 P_\tau\ge e^{-\eta}\frac{1-\eta}{1+\eta}M^B\ge(1-3\eta)M^B .
\]
The upper bound follows from the definition of the operator norm.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
We have $1\le S_d$ and $P_\tau\le M_N+\eta\le S_d+\eta$. Thus $L_j\le S_d$. Lemma~\ref{trunc} also gives
\[
 \max(1,M_N)\le\left(\frac{1+\eta}{1-3\eta}+\eta\right)L_j.
\]
From Theorem~\ref{depththm} we get $\M\le(1+4\eta)\max(1,M_N)$ since $(1+2\eta)/(1-\eta)\le1+4\eta$. Apply Propositions~\ref{proj} and \ref{recover} to obtain
\begin{equation}\label{chain}
 A_p\le
 \frac{(1+\eta)(1+4\eta)}{(1-\eta)^2}
 \left(\frac{1+\eta}{1-3\eta}+\eta\right)L_j
 \le(1+16\eta)L_j .
\end{equation}
For the last inequality, after clearing $(1-\eta)^2(1-3\eta)$ the difference between the two coefficients has numerator
$4\eta(1-21\eta+29\eta^2-9\eta^3)>0$ for $0<\eta\le1/128$.
For the fixed-dimension assertion start with $S_d\le\M/(1-\eta)$ and omit the factor $(1+\eta)/(1-\eta)$. Since $16\eta=2^{-j-2}$, this proves the stated bounds. In particular
\[
 \sum_{j\ge1}|L_{j+1}-L_j|
 \le\sum_{j\ge1}(|A_p-L_j|+|A_p-L_{j+1}|)<\infty ,
\]
and telescoping proves \eqref{series}, with the analogous conclusion for $S_d$. The maximum variant follows from the same inequalities as for $P_\tau$. A running maximum of lower bounds preserves the bounds since it contains the current term.

\paragraph{Schwartz witnesses.}
If $L_j=1$, use the localized cosine from Lemma~\ref{transfer}. Otherwise at least one $x\in\X$ has truncated ratio at least $(1+\eta)L_j$. Its exact tree ratio is at least $(1+\eta)L_j-\eta\ge L_j$. Represent $x$ on the product torus as in Proposition~\ref{lower}. Before projecting to the cells the ratio can only be larger.

Approximate this input in $L^p$ by real vector trigonometric polynomials. Since $\mathcal R_N$ is bounded, both norms converge. Next perform the separated-frequency substitution of Lemma~\ref{transfer}, giving ratios on one torus converging to the polynomial ratio. For such a one-torus input, cosine modulation as in \eqref{cosine} gives mean-zero inputs whose limiting ratio is at least the original one by reflection. Finally multiply by the broad Schwartz envelope in the first part of that lemma. The Euclidean ratios converge to the mean-zero torus ratio. Taking the four errors smaller than $\varepsilon/4$ gives the claimed witness. Normalize its input norm to one and let $\varepsilon=2^{-j}$. This gives an extremizing sequence, in varying dimensions for $A_p$ and in the prescribed dimension for $S_d$. For running maxima use the witness from a maximizing index. If necessary, lift it to the current dimension by the Schwartz product argument of Proposition~\ref{proj}, allowing a further arbitrarily small error. Here the comparison dimensions are chosen nondecreasingly, as in \eqref{dim}.
\end{proof}

\subsection{A uniform version on exponent intervals}
The ceilings in the formula need not be evaluated at discontinuities. Each can be replaced by any greater integer, with all subsequent quantities formed from the choices actually made. Indeed the proof only used lower bounds on $\ell,d,q,N,B,H,\tau$ in that order. This observation also gives a useful variant of the expression.

\begin{cor}\label{compactp}
For fixed $k$ and $1<a\le p\le b_1<\infty$, each partial sum can be chosen to be a continuous function of $p$ given by a single finite array formula throughout the interval. The resulting series converges absolutely and uniformly there. The same holds in fixed dimension.
\end{cor}
\begin{proof}
At each stage take a common integer upper bound on the argument of the ceiling over the interval. After the preceding integers have been fixed, that argument is continuous in $p$ and bounded there. In \eqref{term} only finite norms on fixed arrays and a maximum remain variable. The two-sided estimate holds pointwise with the same relative error. The first continuous partial sum bounds the target from above after multiplication by $1+2^{-3}$. Thus the geometric majorant for the differences is uniform.
\end{proof}

The series determines the least constant without resolving finer comparisons such as equality of the norms in two specified higher dimensions. The error decays geometrically in the index. The rapid growth of the numbers of cells and leaves precludes an inference of practical efficiency.

\section*{Methodology}
OpenAI Codex was used under human direction for the mathematical development, literature searches, drafting and separate reviews of the arguments. The proof is analytic. It uses no numerical experiments or formal proof verification. The reviews were AI-assisted and do not constitute independent expert refereeing.

\end{document}